\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[width=149mm,height=233mm,headheight=14pt,headsep=17pt,footskip=29pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={Berge-Fulkerson covers over torsos of treewidth four},pdfauthor={KeSuu},
pdfsubject={Perfect matchings and graph decompositions}}
\definecolor{ink}{RGB}{23,66,77}
\definecolor{clay}{RGB}{139,64,39}
\definecolor{quiet}{RGB}{72,84,90}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{0pt}%
 {-3.3ex plus -1ex minus -.4ex}{1.6ex plus .2ex}%
 {\centering\normalfont\large\scshape\color{ink}}}
\def\@seccntformat#1{\textup{\csname the#1\endcsname.}\enspace}
\def\ps@paper{\let\@oddfoot\@empty\let\@evenfoot\@empty
 \def\@oddhead{\small\color{quiet}KeSuu\hfil
 \textit{Berge--Fulkerson covers over torsos of treewidth four}\hfil\thepage}
 \let\@evenhead\@oddhead}
\makeatother
\newtheoremstyle{plainink}{8pt plus 2pt}{7pt plus 2pt}{\itshape}{}%
 {\color{ink}\bfseries}{.}{.55em}{}
\theoremstyle{plainink}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\lead}[1]{\par\addvspace{1.6ex}\noindent{\color{ink}\itshape #1.}\enspace\ignorespaces}

\newcommand{\comp}[1]{\overline{#1}}
\newcommand{\HH}{\mathcal H}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\mathbin{\triangle}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\nodept}[2]{\put(#1,#2){\circle*{4}}}
\newcommand{\strand}[6]{\qbezier(#1,#2)(#3,#4)(#5,#6)}
\newcommand{\pairmark}[1]{\begin{picture}(23,14)
 \linethickness{.9pt}\color{clay}
 \ifcase#1 \put(3,2){\line(1,0){17}}\put(3,12){\line(1,0){17}}%
 \or\strand{3}{2}{11.5}{7}{20}{12}\strand{3}{12}{11.5}{7}{20}{2}%
 \or\put(3,2){\line(0,1){10}}\put(20,2){\line(0,1){10}}\fi
 \color{ink}\nodept{3}{2}\nodept{3}{12}\nodept{20}{2}\nodept{20}{12}
 \end{picture}}
\title{Berge--Fulkerson covers over torsos of treewidth four}
\author{KeSuu}
\date{}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\setlength{\unitlength}{.84pt}\pairmark{0}\quad\pairmark{1}\quad\pairmark{2}\par}
\vspace{10pt}
{\LARGE\color{ink}Berge--Fulkerson covers over torsos\\[3pt]of treewidth four\par}
\vspace{10pt}
{\large KeSuu\par}
\end{center}
\begin{abstract}
Let $G$ be a loopless $r$-regular multigraph in which every odd cut has size at least $r$. Suppose $G$ consists of a skeleton and pieces attached to at most four vertices each. Each piece is bipartite or becomes bipartite on deleting one of its attachment vertices. If the skeleton has treewidth at most four after each attachment set is made a clique, then $G$ has $2r$ perfect matchings covering each edge exactly twice. The pieces may have unbounded treewidth. We reduce the proof to junctions on four and five vertices. One parity case requires a finite computation independent of $r$ and the order of $G$. For four-terminal pieces with a saturated box of pair counts, we also characterise replacements that exclude a $K_5$ minor after completion of the terminal clique. Two examples distinguish preserving one prescribed distribution of terminal pairs from preserving them all.
\end{abstract}

\section{Where the width is measured}\label{sec:start}

An \emph{$r$-graph} is a finite loopless $r$-regular multigraph in which
$|\delta(U)|\ge r$ whenever $|U|$ is odd. Throughout, $r$ is a positive
integer. We distinguish parallel edges. A \emph{$q$-cover} is a list of
$qr$ perfect matchings, with repetitions allowed, in which each edge
occurs $q$ times. Seymour's generalised Berge--Fulkerson conjecture
\cite{Seymour,Ma} asks for a $2$-cover of every $r$-graph.

Keep a set $S$ of vertices and some edges on $S$ as a skeleton. Partition
the remaining edges among pieces $F$. Their private vertex sets partition
$V(G)\setminus S$, and each piece meets the skeleton in a set $T_F$ of
\emph{terminals}. Pieces can share terminals but no edges. In the simple
support of the skeleton make each $T_F$ a clique. Call the resulting
simple graph the \emph{torso}. The extra edges are used only to measure
width.

\begin{thm}\label{main}
Suppose that an $r$-graph has such a presentation with
$|T_F|\le4$ and torso of treewidth at most four. Suppose also that each
$F$, including its terminals, is bipartite or that $F-x$ is bipartite
for some $x\in T_F$. Then the graph has a $2$-cover.
\end{thm}

Taking no pieces gives the conjecture for all $r$-graphs of treewidth
at most four. At the other extreme a single piece can contain an
arbitrarily large complete bipartite graph. Neither the bipartitions
nor the exceptional terminals have to agree across pieces.

\begin{figure}[!ht]
\centering\small
\setlength{\unitlength}{1pt}
\newcommand{\twintree}[4]{%
\begin{picture}(97,42)
\color{ink}\linethickness{.75pt}
\strand{14}{6}{24}{13.5}{34}{21}\strand{14}{36}{24}{28.5}{34}{21}
\strand{63}{21}{73}{13.5}{83}{6}\strand{63}{21}{73}{28.5}{83}{36}
{\color{clay}\linethickness{1.3pt}\put(34,21){\line(1,0){29}}}
\nodept{34}{21}\nodept{63}{21}
\multiput(14,6)(69,0){2}{\circle*{3.3}}
\multiput(14,36)(69,0){2}{\circle*{3.3}}
\put(6,36){\makebox(0,0){$#1$}}\put(6,6){\makebox(0,0){$#2$}}
\put(91,36){\makebox(0,0){$#3$}}\put(91,6){\makebox(0,0){$#4$}}
\end{picture}}
\twintree{0}{1}{2}{3}\qquad\twintree{0}{2}{1}{3}\qquad\twintree{0}{3}{1}{2}
\caption{Identifying equal labels gives the Petersen graph. The six
unlabelled vertices stay private. The torso is $K_4$.}\label{pet}
\end{figure}

\clearpage
\lead{Why the factor two matters}
Figure~\ref{pet} shows the three splits of four vertices into pairs.
For each split introduce an edge $uv$ on fresh vertices, join $u$ to one
pair and $v$ to the other. The resulting graph is bridgeless and cubic, hence a $3$-graph. It has no
$1$-cover. In a three-edge-colouring, the
two edges from $u$ to the terminals have different colours, as do those
from $v$. Both pairs miss the colour of $uv$. Each colour occurs four
times at the terminals, so the three private edges have different colours.
For a fixed colour, the two trees using it at the terminals select
complementary pairs, one endpoint from each side of their respective
splits. Both selected pairs must therefore belong to the third split.
In each tree the choices for its two colours must be complementary,
yet they would belong to different splits.

\lead{Matching counts}
A matching-mimicking network records which terminal sets can occur
in one matching covering the private vertices \cite{EV,Eppstein}.
For a cover the rows share an additional constraint. Each edge has to
be used a prescribed number of times across all rows. We keep the
counts of the terminal sets and prove that these counts can be realised
with the original edge multiplicities. Related gluing along tight cuts
and replacement at three vertices occur in \cite[Sections 2--3]{Ma}.
Four vertices leave a genuine choice of counts.

The unrestricted conjecture remains open. First we prove the whole-graph width bound by
induction on the number of bags and a finite calculation at a single
five-vertex bag. This part uses no census of small graphs. Then we
replace large pieces while keeping one fractional system of counts.
The last two sections ask how much of this information survives if
the replacement must also exclude a $K_5$ minor. Only the separate
onefold corollary uses the planar colouring result of \cite{JMS}.

\section{What passes through four vertices}\label{sec:four}

A \emph{row} of a piece $F$ is a matching covering all its private
vertices. Its \emph{mask} is the subset of terminals it covers. A
\emph{balanced law} gives the rows nonnegative real weights of sum $r$
and each individual edge total weight one. A \emph{$q$-table} consists
of $qr$ rows using each edge $q$ times. In both definitions private
degrees are $r$ and terminal degrees $d_i$ are at most $r$.
Write $P_F$ for the polytope of mask counts of balanced laws and
$\HH_F(q)$ for the count vectors of $q$-tables. Call $F$ \emph{saturated}
if $\HH_F(q)=qP_F\cap\ZZ^{2^{|T_F|}}$ for every positive integer $q$.

On a closed graph, a balanced law exists precisely for an $r$-graph.
Necessity follows by counting across an odd cut. For sufficiency apply
Edmonds' perfect matching polytope theorem \cite{Edmonds} to the
constant edge vector $1/r$. We often join local laws by first choosing
a tuple of masks which partition the common vertices, then drawing a
row of each piece conditional on its mask. This works whenever the
tuple distribution has the prescribed local counts after multiplication
by $r$. For integer tables one simply permutes rows within equal masks.

\lead{Complementary masks}
Let $T$ have size four. We may pad a smaller boundary with unused
labels. The parity of a mask equals the parity of the private order.
The eight possible masks form four \emph{modes} $\{M,\comp M\}$,
where $\comp M=T\setminus M$. Choose one representative per mode.
Its sign vector $s_M=2\one_M-\one$ is orthogonal to the other three
and has squared length four. With $n(M)$ denoting the count of $M$,
\begin{equation}\label{diff}
 n(M)-n(\comp M)=\tfrac14 s_M\cdot(2d-r\one).
\end{equation}
These differences are integers. In even parity this follows from
$\sum d_i$ even and $\sum_i s_{M,i}$ divisible by four. In odd parity
complement one bit first, replacing $d_i$ by $r-d_i$. The degree sum
then becomes even by handshaking.

In each mode choose the more frequent mask, breaking ties arbitrarily.
Write $b_m$ for its excess over the other mask. The counts in mode
$m$ have the form
\begin{equation}\label{layer}
 (b_m+w_m,w_m),\qquad \sum_m w_m=L=\tfrac12(r-\sum_m b_m).
\end{equation}
Here $L$ is integral by reducing any coordinate of
$2d-r\one=\sum_m b_m s_m$ modulo two, with signs taken at the chosen
masks. All these quantities scale by $q$ in a $q$-table.

\lead{A choice between two modes}
Set aside the excess rows. Pair the remaining rows in each mode with
their complements, splitting weights if necessary. The symmetric
difference in such a pair has two alternating paths whose ends are the
four terminals. Exchanging the edges along one path changes the mode
and preserves each edge count. Each pair therefore offers two distinct
modes, the old one and a second one. The exchanges for different pairs
use disjoint row slots.

Index the six edges of the complete graph on the four modes by $e$.
A vector $p=(p_e)$ of total $L$ describes $p_e$ units offered to the
two ends of $e$. Write $O(p)$ for the set of resulting mode counts.
By the bipartite flow theorem,
\begin{equation}\label{orient}
 w\in O(p)\quad\Longleftrightarrow\quad
 w(\text{all modes})=L,\qquad w(U)\ge\sum_{e\subseteq U}p_e
 \quad\text{for every set of modes }U .
\end{equation}
Integral data permit integral choices. A table yields one such vector
$p$, usually among many. A \emph{canonical piece} with data $(b,p)$
has exactly the counts \eqref{layer} with $w\in O(p)$ and, at every
scale, all and only the integral counts described by $(qb,qp)$.

\begin{lem}\label{physical}
For every choice of excess masks, nonnegative integral excesses and
nonnegative integral $p$ with $\sum b_m+2\sum p_e=r$, there is a
canonical piece. It has a tree decomposition of width at most four
with all four terminals in one bag.
\end{lem}

\begin{proof}
To flip a bit at a terminal of degree $d$, make it private and attach
a new terminal by $r-d$ parallel edges. The new terminal is used just
when the old one was missed. Give the new edges equal shares of these
uses, or $q$ uses each in a table. This construction also works for
$d=r$. To move the terminal bag across a flip, put the old and new
labels together in a bag with the other three labels, then forget the
old one.

Flip the bits of one chosen excess mask to make it empty. The other
three representatives are intersecting pairs, hence a star or a
triangle. In the star case flip its centre as well. All representatives
are now singletons. Use a private vertex $z$ and a spoke $zi$ per
excess singleton $i$. For an offer between modes $i,j$ (indexed by
their singletons), add $zi,zj$ and the edge on the other two terminals.
Either spoke may accompany the latter edge, leaving the other spoke
as a singleton row. Conversely each terminal edge in a row determines
one of the two allowed missing labels of its triple. The triple counts
determine $w$, with all other counts forced by \eqref{diff}.

In the triangle case call the missed terminal $v$, and the others
$1,2,3$. Mode $0$ consists of the empty and full masks. Mode $i$
consists of $vi$ and $jk$, where $\{i,j,k\}=\{1,2,3\}$ and juxtaposition
denotes a pair. All excess masks avoid $v$. Use three paths
$i\,a_i\,b_i$ and a triangle on the $b_i$. Put
$S_i=ia_i$, $A_i=a_ib_i$, $B_{ij}=b_ib_j$.
The table gives one or two rows of edges for each unit of input.
Each unit uses fresh copies.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Input & First row & Second row\\
\midrule
Empty excess & $A_1,A_2,A_3$ & \\
Excess $jk$ & $S_j,S_k,B_{jk},A_i$ & \\
Offer $0,i$ & $vb_i,S_1,S_2,S_3,B_{jk}$ & $A_1,A_2,A_3$\\
Offer $j,k$ & $va_i,S_j,B_{ij},A_k$ & $S_i,S_k,B_{ik},A_j$\\
\bottomrule
\end{tabular}
\end{center}
For the third line the alternative is
$(vb_i,S_i,A_j,A_k)$ and $(S_j,S_k,B_{jk},A_i)$.
For the last line interchange $j,k$. These alternatives preserve
the entire edge multiset. Conversely $vb_i$ forces $S_i$, and $va_i$
precludes $S_i$. Thus the row using $v$ selects one of precisely the
advertised modes for that edge. Its mask is always on the side without
excess. This proves both inclusions, also for real weights.

With the terminal clique present, eliminate $a_i$ and then $b_i$ for
$i=1,2,3$ in order, adding a clique on the remaining neighbours each
time. At $a_i$ there are at most $i,b_i,v$ and at $b_i$ at most $v,i$
and the two other current leg ends. The hub construction is immediate.
Undo the flips by the bags above.
\end{proof}

\section{Gluing across a four-vertex cut}\label{sec:glue}

Split a graph into two shores meeting in four vertices, with each
edge assigned to just one shore. A \emph{test} retains one shore and
replaces the other by any canonical piece with the same terminal
degrees and private parity as the removed shore. Call the test
\emph{legal} if the resulting graph is an $r$-graph. The following
implication lets us induct on a decomposition even when a test
increases the number of vertices.

\begin{lem}\label{glue}
If the original graph is an $r$-graph and every legal test in both
directions has a $2$-cover, so does the original graph.
\end{lem}

\begin{proof}
Complement the masks of the second shore. Both shores now have the
same excesses, signs and $L$. In comparing offer vectors, also index
each edge on the second shore by the \emph{disjoint} edge on the
first. Two vectors $x,y$ of mass $K$ permit a common choice of modes
exactly when
\begin{equation}\label{compatible}
                     x_i+y_i\le K\quad(1\le i\le6).
\end{equation}
Indeed, match offers with intersecting endpoint sets. Each type
excludes only its opposite type, and two distinct types together see
every type. The capacitated marriage theorem proves the assertion over
the reals and over the integers. Conversely a common choice pairs
offers at the chosen modes.

Let $\mathcal F_X$ consist of the offer vectors obtained by pairing
rows of balanced laws on the first shore. It is compact and convex.
One may put nonnegative weights on the finitely many unpaired excess
rows and on pairs of opposite rows with a specified alternate choice.
The excess totals and edge counts are linear equations on these
weights. Define $\mathcal F_Y$ similarly. Half of each offer vector
from a double table belongs to the respective set. Put
\[
 l_i=\left\lfloor\min_{z\in\mathcal F_X}z_i\right\rfloor,\qquad
 t_i=\left\lfloor\min_{z\in\mathcal F_Y}z_i\right\rfloor.
\]
The global law gives compatible vectors, so $l_i+t_i\le L$.
Also $\sum l_i,\sum t_i\le L$.

\smallskip
\noindent\emph{Which tests are legal?}
Take any integral offer vector $p$ of mass $L$ for the second shore
with $p_i\le L-l_i$. Some $z\in\mathcal F_X$ satisfies
$D=\max(0,\max_i(z_i+p_i-L))<1$.
Otherwise the six closed sets $z_i+p_i\ge L+1$ cover $\mathcal F_X$.
They are disjoint since $\sum_i(z_i+p_i)=2L$, so one contains this
connected set. That contradicts the definition of $l_i$.

The maximum mass of matched offers is $L-D$ by the same marriage
test. Join the corresponding rows and the excess rows to get perfect
matchings of mass $r-2D>r-2$, using every edge with weight at most one.
The test is $r$-regular. Every odd cut has size congruent to $r$ modulo
two, hence size at least $r$. By hypothesis this legal test has a
$2$-cover. Its restriction gives an actual first-shore offer vector
$x$ of mass $2L$ satisfying
\begin{equation}\label{menu}
                     x_i\le 2(L-p_i)\quad\text{for all }i,
\end{equation}
because the other histogram can be realised by orienting $2p$.
The same implication holds with the shores exchanged.

\smallskip
\noindent\emph{Choosing the two tables together.}
Restrict attention to actual double-table vectors with
$x_i\le2(L-t_i)$ on the first shore and $y_i\le2(L-l_i)$ on the
second. Both families are nonempty. For example, choose integers
$t_i\le p_i\le L-l_i$ of sum $L$ and use \eqref{menu}. The lower
bounds sum to at most $L$ and the upper bounds to at least $L$.

Let $M$ be the largest entry in either family, say $x_i=M$.
Round $x/2$ to an integer vector $p$ of sum $L$, rounding entry $i$
up if necessary. The half-integer entries occur in even number, and
$l_j\le p_j\le L-t_j$. The reversed form of \eqref{menu} yields
$y_j\le2(L-p_j)$, so $y$ is in the second family.
At $i$ we have $x_i+y_i\le2L$. At every $j\ne i$,
$x_j\le2L-M$ and $y_j\le M$. Now \eqref{compatible} pairs all
offers integrally. Exchange along the prescribed alternating paths
and join the rows with complementary masks.
\end{proof}

\section{A tree of junctions}\label{sec:bags}

A \emph{junction} consists of a central set $B$ and canonical pieces
with terminals in $B$, disjoint private vertices and no other edges.
At each vertex of $B$ the pieces contribute degrees summing to $r$. We require a balanced law on the
junction. Call a piece even or odd according to its private order.

\begin{prop}\label{junction}
Each of the following junctions has a $2$-cover.
\begin{itemize}\setlength\itemsep{0pt}
\item Four vertices with three pieces on the same four terminals.
\item Five vertices with one piece on each of the five four-element faces.
\end{itemize}
A face may carry an empty piece with $r$ empty rows.
\end{prop}

We first give the deduction which makes these two assertions useful.
We prove the proposition in the rest of this section and in
Sections~\ref{sec:roles}--\ref{sec:compute}.

\begin{thm}\label{whole}
Every $r$-graph whose simple support has treewidth at most four has a
$2$-cover.
\end{thm}
\begin{proof}[Proof from Proposition~\ref{junction}]
On four vertices regularity gives equal multiplicities on opposite
edges, so these pairs suffice. The cases of zero or two vertices are immediate. Otherwise take a decomposition with bags of size five
and adjacent intersections of size four. For completeness, fill the
bags of a width-four decomposition to cliques. Successively take a
vertex confined to a leaf bag, removing redundant bags as necessary.
Its later neighbours form a clique of size at most four. In reverse
order put the last five vertices in one bag. Attach each earlier
vertex to a bag containing its later neighbours, extending that
neighbour set to four vertices of that bag. Every clique is contained
in a bag by the subtree intersection property.

Give each actual edge a leaf on a four-element face of a bag
containing its ends. The leaf is a canonical piece with one pair
row and $r-1$ empty rows. For each face $T$ the bags containing $T$
form a subtree, with all its links labelled $T$. Replace those links
by a tree of junctions on $T$ joining the incident bags and the edge
leaves assigned to $T$. More explicitly, take one node on $T$ adjacent
to all these bags and leaves, then split any high-degree node into
a tree of trivalent nodes on the same $T$. Omit unused faces and
suppress degree-two nodes on $T$. This preserves the tree and the connected
occurrences of each vertex. Each five-vertex node has at most one
branch per face. There are no edges stored at internal nodes.

Induct on the number of internal nodes, allowing arbitrary canonical
leaves. At one node use the proposition, padding vacant faces with
empty pieces. Otherwise cut a link between internal nodes. Its
intersection consists of four vertices, and there is no edge between
the two private sides. In either test of Lemma~\ref{glue} a single
new canonical leaf takes the place of the discarded subtree.
Every legal test thus has fewer internal nodes, irrespective of the
order of its new piece. The lemma completes the induction.
\end{proof}

\lead{Four vertices and three even pieces}
Index the pieces by $i$. For each of the three pair modes $j$ write
the two counts in piece $i$ as $P_{ij}+w_{ij}$ and $Q_{ij}+w_{ij}$,
where $P,Q$ give the two sides of the fixed excess in a common
order. The fourth mode is full versus empty. Every full mask occupies
a row alone. In each pair mode one must match opposite masks in
distinct pieces. The real law implies
$\sum_i P_{ij}=\sum_i Q_{ij}=B_j$. The only extra conditions on
the local choices \eqref{orient} are
\begin{equation}\label{threeeven}
  2w_{ij}-\sum_k w_{kj}\le B_j-P_{ij}-Q_{ij}.
\end{equation}
These are the singleton marriage inequalities excluding the diagonal.
They suffice since the rows assembled from full masks and matched
pairs use exactly $4r$ terminal incidences, hence have total mass
$r$. All remaining local slots are empty.

Take a vertex of this feasible polytope. On its smallest local face
in each $O(p)$, the affine equations are disjoint sums of coordinates
equal to integers. Indeed, expose the face by a linear functional.
Each offer with unequal endpoint values is fixed at one end.
The remaining offers span all zero-sum directions in each connected
component of the tied edges, by taking a spanning tree. Coordinates
fixed by singleton components are integral.

In any mode $j$ at most one independent tight row of
\eqref{threeeven} remains after deleting fixed coordinates. If two
pieces attain equality, their combined counts already account for
both sides of the mode, so the third has zero count. Its coordinate
is fixed on the local face, and the two rows restrict to opposites.
Thus, after choosing independent tight rows and substituting the
fixed coordinates, each column of the active system has at
most two nonzero entries, each $1$ or $-1$. Such a full-rank system
with integral right side has a half-integral solution. To see this,
take a square nonsingular subsystem and expand along rows or columns
of degree one. In the remaining system every row and column has
degree two, so each component is a cycle. Substitution around it
gives twice one variable equal to an integer, since the system is
nonsingular. Back substitution preserves half-integrality.
Doubling now permits integral choices and pairings.

\lead{Removing the even pieces when several pieces are odd}
Two cases admit the same reduction. There are either two odd pieces
at four vertices or three at five vertices. In every row at most
two vertices are left after a singleton from each odd piece.
Each even piece can therefore use only a pair or the empty mask.
Offers involving the full mode are forced away from it. The remaining
three counts in each even piece have integral individual bounds and
a fixed integral sum by \eqref{orient}, since a two-element subset is
the complement of a singleton.

Replace the pairs by edges on the centre with their current real
weights. A mode variable $w_j$ contributes $w_j$ to each of two
opposite pairs. This keeps all degrees fixed and gives a real
perfect matching law on the weighted graph. We claim that one can
choose the variables integrally while preserving every odd-cut
inequality. Only a cut splitting the four terminals two against two
sees a variable, and its contribution from the free counts is
$2(L-w_j)$ for the mode of the split. With two even pieces their
faces omit different vertices. A cut splitting both corresponds to
a pair in their three common vertices or its complement. Index both
lists of modes by these three common pairs. Every variable cut
inequality is now an upper bound on one variable or on the sum of
the two variables with the same index. The bounds are integral.
Indeed, any integral local choices give an integral regular graph,
so the constant in an odd cut is congruent to $r$ modulo two.
Send each piece's fixed total to the three indices along arcs with
the individual bounds, bounding the total received at each index
by the joint bounds. The real solution gives an integral flow.

Use distinct copies of the resulting edges, keeping track of their
origins. The reduced graph is an $r$-graph. At most one new edge can
occur in a row, so any cover of this graph lifts at the same scale
by the canonical tables.

\lead{Two odd pieces on four vertices}
Call the pieces $A,B$. Write $t_{Ai}$ for the count of triples missing
$i$ and $t_{Ai}+e_{Ai}$ for the singleton count at $i$, and similarly
for $B$. The $e$'s are fixed signed integers. A triple in one piece
requires its complementary singleton in the other. For each new edge
$uv$ the two remaining terminals must receive one singleton each.
Piece $A$ must supply
\[
                     e_{Ai}+t_{Ai}-t_{Bi}
\]
singletons at $i$ to these edge rows. This is an integral flow
problem. Supply the variable parts of $t_A$ from its offer nodes
to their allowed labels, and draw the variable parts of $t_B$ from
the labels into its offer nodes. At label $i$ put the fixed supply
$e_{Ai}$ plus the fixed triple count of $A$ minus that of $B$.
For each new edge copy put a unit demand accessible from its two
remaining labels. A law on the reduced graph proves feasibility.
Integral flow assigns one label per edge to $A$. The other goes to
$B$, whose required counts follow from the terminal degrees.
This yields even a $1$-cover.

\lead{Five vertices}
The number of odd pieces is odd. If all five are odd, each uses one
singleton per row. The resulting integral piece-by-vertex matrix
has every line sum $r$ and splits into $r$ permutation matrices by
K\"onig's theorem.

With three odd pieces, apply the even-piece reduction above. Absorb
one new edge at a time into an odd piece whose face contains both
ends. Such a face exists among the three distinct omissions.
More precisely, if the current graph fails, cut off that piece and
the edge on its four terminals. Every legal test retaining this side
succeeds by the four-vertex case, the edge being an even canonical
piece. Lemma~\ref{glue} therefore gives a failing legal test replacing
this side by a single odd canonical piece. Repetition would leave a
failure with just three odd pieces.

Each omitted vertex lies on the other two faces. At one such vertex
flip its bit in both incident pieces. Exactly-one occupancy is
preserved, as are the summed degrees. Translation permutes the masks
and the offers, so Lemma~\ref{physical} realises the translated data.
The translation of a balanced law gives a balanced law, and a double
table translates back by realising the original counts and aligning
rows. We have reduced to one odd piece and two even ones. Add empty
pieces on the unused faces. It remains to prove the case of one odd
piece, allowing all four even pieces to be present.

\section{One odd piece at five vertices}\label{sec:roles}

Write $I=\{0,1,2,3\}$ and denote the fifth vertex by $*$. The odd
piece uses the face $I$. Even piece $i$ omits $i$. In a row, the
piece occupying $*$ determines what can happen everywhere else.
Its mask is either its full face, leaving the singleton $i$ to the
odd piece, or a pair $\{*,j\}$. Call the latter a left occurrence
of type $(i,j)$. There are twelve types.

In even piece $i$, mode $j$ consists of $\{*,j\}$ and the pair
$I\setminus\{i,j\}$, called a right occurrence of the same type.
The remaining mode is full versus empty. Denote the free count of
mode $j$ by $y_{ij}$. The left and right counts are respectively
$P_{ij}+y_{ij}$ and $Q_{ij}+y_{ij}$, with fixed nonnegative integral
excesses. The full-mode count follows from their local sum.

\begin{figure}[ht]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(350,69)
\small
\put(9,48){\makebox(0,0)[l]{\itshape Two pairs}}
\put(9,17){\makebox(0,0)[l]{\itshape One pair}}
\multiput(104,48)(0,-31){2}{\color{ink}\linethickness{1.2pt}
 \put(0,0){\line(1,0){36}}\nodept{0}{0}\nodept{36}{0}}
\put(176,48){\color{clay}\linethickness{1.2pt}\put(0,0){\line(1,0){36}}
 \nodept{0}{0}\nodept{36}{0}}
\put(248,48){\circle{6}}
\put(176,17){\linethickness{.65pt}\put(0,0){\line(1,0){72}}
 \put(0,0){\circle{6}}\put(36,0){\circle{6}}\put(72,0){\circle{6}}}
\put(104,61){\makebox(0,0){$*$}}\put(140,61){\makebox(0,0){$j$}}
\put(176,61){\makebox(0,0){$a$}}\put(212,61){\makebox(0,0){$b$}}
\put(248,61){\makebox(0,0){$c$}}
\put(274,48){\makebox(0,0)[l]{odd mask $c$}}
\put(274,17){\makebox(0,0)[l]{odd mask $abc$}}
\end{picture}
\caption{After $\{*,j\}$ has been chosen, a second piece can take a
pair from the remaining three vertices, or the odd piece takes all three.
Lines group terminals in a mask and need not be graph edges.}\label{rolesfig}
\end{figure}

For each compulsory triple in the odd piece make a right request
with its missing label. Each offer in that piece produces a right
request with two possible missing labels, since each choice gives one
triple and its complementary singleton. Group the requests by their
four singleton and six two-element lists. Their demands are integers.
The bipartite graph of permitted partners is
\begin{align}
 (i,j)&\sim (k,l) &&\text{if }i\ne k\text{ and }j\in\{k,l\},\label{adj}\\
 (i,j)&\sim U &&\text{if }j\in U,\quad |U|\in\{1,2\}.\notag
\end{align}
In the first line the right pair avoids $j$ and comes from a
different piece. The one uncovered label receives an odd singleton.

\begin{lem}\label{transport}
For even-piece choices satisfying \eqref{orient}, realisability is
equivalent to transportation of the twelve left counts to the
twenty-two right counts along \eqref{adj}. This holds for real laws
and, with integral choices and transport, for tables at any scale.
\end{lem}
\begin{proof}
Each left occurrence meets exactly one partner as in
Figure~\ref{rolesfig}. Conversely the request assignments prescribe
the odd triples and the choices of the odd offers. Add the full masks
from the even pieces as separate rows. Counting uses of $*$ gives
the required row total. At a label $j$ the number of remaining
singleton slots is the odd degree there minus the number of its
triples containing $j$. This is exactly the prescribed singleton
count. Each even piece has the prescribed nonempty masks and hence
the right empty count. Realise the local choices and align the rows.
\end{proof}

\lead{Why only finitely many systems occur}
Let $N(X)$ denote the neighbours of a set $X$ of left types.
Total supply equals total demand for all choices because each
$y_{ij}$ enters both totals equally and a real law exists. Impose
the Hall inequalities that the supply on $X$ is at most the demand
on $N(X)$, together with \eqref{orient}. Choose a vertex $y$ of this
nonempty bounded polytope. The coefficients of a Hall row are
\begin{equation}\label{rho}
             \rho_X(s)=[s\in X]-[s\in N(X)]
\end{equation}
on the twelve variables $s=(i,j)$, reading the second indicator on
the right copy. Its right side is integral.

Fix all integral coordinates of $y$ at their current values. Let $F$
be the set of the remaining coordinates. On the smallest local face
of each orientation polytope, tied components give integer totals as
in Section~\ref{sec:bags}. The component containing the full mode
imposes no equation after that mode is projected out. Among the
three other modes there is at most one component with nonintegral
entries and an independent fixed sum. Write $Q_i$ for its nonintegral
entries, or $\varnothing$ if there is no such component. A nonempty
$Q_i$ has size two or three. Fixing the integral coordinates has
therefore left dimension
\[
 d=|F|-\#\{i:Q_i\ne\varnothing\}.
\]
The point is relatively interior in this restricted local face.
The tight Hall rows must span its $d$ directions, since otherwise
a short two-sided perturbation contradicts extremality.

\begin{lem}\label{chain}
There are $d$ strictly nested proper tight sets giving independent
rows on these directions. Append the empty and full sets as endpoints.
In every successive difference of left sets and their neighbourhoods,
each new left type in $F$ has a new neighbour. If $d>0$, at least two
occurrences from $F$, counted on the two sides together, enter in
each step.
\end{lem}
\begin{proof}
Tight sets are closed under union and intersection. Indeed, adding
two zero slacks gives the slacks of the union and intersection plus
the demand on $(N(X)\cap N(Y))\setminus N(X\cap Y)$. All three terms
vanish. Each right copy in $F$ has positive demand, so on $F$ the
rows \eqref{rho} are additive under union and intersection in the
sense of a lattice valuation.

Along a maximal tight chain take two consecutive sets $A\subset B$.
For tight $X$, the set $A\cup(B\cap X)$ is either $A$ or $B$.
By the valuation identity the change from $\rho_{A\cap X}$ to
$\rho_{B\cap X}$ is zero or $\rho_B-\rho_A$ on $F$. Summing proves
the spanning assertion. Choose independent rows from that chain.
Both endpoint rows are zero.

A tight prefix uses all the demand in its neighbourhood. Thus positive
transport stays within the successive differences, called blocks.
Each new fractional left occurrence needs a neighbour there.
In each block the two total margins agree. Exactly one nonintegral
entry is impossible, and no such entries would give equal consecutive
projected rows, contradicting independence including at either end.
\end{proof}

\section{Repairing the fractional part}\label{sec:compute}

We give the finite calculation in detail. Its input is just the
compatibility graph \eqref{adj}. No upper bound on a degree, an edge
multiplicity or a graph order enters the calculation.

\lead{The integer systems}
For each of four groups choose a subset of its three types for $F$,
and either no sum constraint or a subset $Q_i$ of those types of
size at least two. There are $8+6+1=15$ possibilities per group.
If all $Q_i$ are empty, differences of consecutive prefix rows give
a submatrix of a directed incidence matrix, with one redundant block
row discarded. It is totally unimodular. With a single constraint of
size two, retain both columns and append the two-entry sum row.
Expansion in that row bounds the absolute determinant by two.
Thus these cases already lie on the half grid. In all other cases
choose one reference type in each $Q_i$ and eliminate it using the
integral sum. In \eqref{rho} this subtracts its column from the
others of that same $Q_i$.

For each resulting $d$-column shape, up to simultaneous permutations
of $I$, enumerate the chains of Lemma~\ref{chain}, allowing all
subsets of the twelve left types, whether tight or not. Skip zero,
repeated or opposite rows and branches too short to reach the last
block. Let $A$ be the resulting square matrix, $D=|\det A|$.
A nonsingular system has $Dy$ integral. For $D>2$ enumerate
$\ker(A\bmod D)$ by adding columns of the adjugate modulo $D$.
These generate the kernel because $Az=Du$ implies
$z=\pm\operatorname{adj}(A)u$. Its order is $D$, for instance by
Smith normal form. Recover each reference residue as the negative
sum of its companions. Retain only residues $g=Dy\bmod D$ with
support exactly $F$ and $2g\ne0\bmod D$.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}crrr@{}}
\toprule
$D$ & Prefix systems & Forest remainders & Distinct margins\\
\midrule
0 & 1\,483\,815 & --- & ---\\
1 & 1\,141\,728 & --- & ---\\
2 &   311\,284 & --- & ---\\
3 &    28\,180 & 10\,012 & 1\,459\\
4 &     3\,704 & 80 & 26\\
5 &         80 & 0 & 0\\
\bottomrule
\end{tabular}
\caption{Counts after restricting to nonintegral coordinates.
The $34\,241$ labelled shapes requiring enumeration have $1\,578$
orbits. The last two columns use the identifications below.}\label{counts}
\end{table}

\lead{Why a forest suffices}
Let $E$ be the edges of \eqref{adj} within the blocks. Keep one copy
of each triple $(D,g,E)$. Multiply the original transportation margins
by $D$. There is an integral transport $Z$ on $E$ with these margins
and forest support. Indeed, on a positive cycle one can alternately
add and subtract until an edge disappears, and on a forest leaf
elimination gives integral entries. Reduce each entry of $Z$ modulo
$D$ to obtain $R$ with entries between zero and $D-1$. Its positive support
is still a forest. Its vector $b$ of incident sums satisfies
\begin{equation}\label{mod}
               b\equiv(g,g,0^{10})\pmod D .
\end{equation}

The program first discards triples having a component with unequal residue totals
on the two sides. It then removes a minimum positive-degree vertex,
trying every residue on all but its last incident edge. The last is
forced by \eqref{mod}. Subtract the assigned values at the other
ends and continue. Positive cycles can be rejected as soon as they
form. At the end we keep only assignments that satisfy all congruences,
including those at vertices left isolated during the removal. This enumeration works over
$\ZZ/4\ZZ$ without dividing by a nonunit. Table~\ref{counts} counts
these forests before identifying equal $(D,g,b)$.

\lead{Returning to double counts}
Keep $2\lfloor Z/D\rfloor$ entrywise. For each type $s$ try both
roundings of $2y_s$, writing the result $2y_s+\delta_s/D$.
Thus $\delta_s\in\{-(2g_s\bmod D),(-2g_s)\bmod D\}$, with residues
in $\{0,\ldots,D-1\}$. For the full mode of a group put
$\delta_0=-\sum_s\delta_s$ and $g_0=-\sum_sg_s\bmod D$, summing
within that group. Here the subscript $0$ denotes the full mode
only. Require, for every nonempty proper subset of the four modes,
\begin{equation}\label{round}
                \delta(U)\ge -2\bigl(g(U)\bmod D\bigr).
\end{equation}
Indeed the adjusted sum on $U$ is then at least
$2\lfloor w(U)\rfloor$, so it meets twice the integral lower bound
in \eqref{orient}. The total is unchanged. Finally require integral
transport on the \emph{whole} graph \eqref{adj} with margins
\begin{equation}\label{resid}
                    \frac{2b+(\delta,\delta,0^{10})}{D}.
\end{equation}
Reject negative margins. The test is ordinary bipartite matching
after making one slot per unit of margin. We are free to leave
the original tight face.

\par\penalty-300\relax
\begin{lem}[Finite calculation]\label{finite}
Every one of the $1\,485$ distinct triples $(D,g,b)$ in
Table~\ref{counts} admits a choice satisfying \eqref{round}
and \eqref{resid}.
\end{lem}
\begin{proof}
The accompanying program \texttt{anc/verify\_junctions.py} enumerates
the systems and the residual forests as described above.
The functions \texttt{choices} and \texttt{match} test the displayed
conditions by exhaustive local rounding and augmenting paths.
All computations use integers. Run
\texttt{python anc/verify\_junctions.py} with Python 3.10 or later
and assertions enabled. The program checks both the counts and the
existence of a successful choice for each triple.
\end{proof}

\begin{proof}[Completion of the proof of Proposition~\ref{junction}]
For a half-integral vertex, double the mode counts and use integral
flow in \eqref{orient} and \eqref{adj}. Otherwise apply
Lemma~\ref{finite}. Adding the new transport to the retained
$2\lfloor Z/D\rfloor$ gives exactly the doubled fixed counts with
the adjusted mode counts. Condition~\eqref{round} permits integral
orientation of the doubled offers. Lemma~\ref{transport} gives a
$2$-cover. This finishes the last parity case, and hence also the
proof of Theorem~\ref{whole}.
\end{proof}

\section{Replacing a large piece}\label{sec:piece}

For pieces in Theorem~\ref{main} one can say more than the test
lemma requires. We shall keep a specified point of $P_F$ while
requiring that \emph{every} integer table of the replacement lift
back to $F$ with the same masks.

\begin{lem}\label{box}
Each piece of Theorem~\ref{main} admitting a balanced law is saturated.
After padding and bit flips, either its counts are fixed or it has
only pair masks and a fixed number $h$ of full masks. In the latter
case its three free pair counts satisfy exactly
\begin{equation}\label{boxeq}
  0\le w_j\le u_j,\qquad \sum_{j=1}^3 w_j=L,\qquad
  u_j\in\ZZ,\quad u_j\le L,\quad \sum_j u_j\ge2L .
\end{equation}
The $u_j$ may be taken to be the actual maxima.
\end{lem}
\begin{proof}
Pad to four terminals and choose $x$ so that $F-x$ is bipartite.
Split $x$ into two vertices on opposite sides according to the
colours of its neighbours. The two halves cannot both be used.
By the relay operation of Lemma~\ref{physical}, bring all five
terminals to the same side. Write $p$ for use of the unflipped half
and $s$ for nonuse of the flipped half in the original split graph.
The restriction becomes $p\le s$, and use of $x$ is $1+p-s$.
The other terminals are $1,2,3$, up to fixed flips.

Every row now uses a constant number $k$ of terminals by the difference
of the two private part sizes. If $k\ge3$, flip all five and replace
$(p,s)$ by $(1-s,1-p)$. Thus $k\le2$. For $k\le1$ the counts are
forced, and $p$ has zero degree. K\"onig's bipartite edge-colouring
theorem on $q$ copies of the edges gives $qr$ rows with the prescribed
counts, allowing empty colours.

Suppose $k=2$. Write $d$ for the new terminal degrees. The possible
masks and counts in these coordinates are
\[
 n(ps)=d_p,\qquad n(sj)=a_j,\qquad
 n(kl)=r-d_s-d_j+a_j,\qquad \sum_j a_j=d_s-d_p,
\]
where $\{j,k,l\}=\{1,2,3\}$ in the pair formula.
Partition the edges between rows using $s$ and all other rows.
In the first batch prescribe degree $d_s$ at each private vertex and
at $s$, degree $d_p$ at $p$, and degree $a_j$ at $j$. Require
$0\le a_j\le d_s$ and $0\le d_j-a_j\le r-d_s$.
With an arc for each edge of capacity one this is a bipartite
degree flow. All requirements scale by $q$.

For integral data a feasible flow has an integral solution.
Colour the two resulting multigraphs with $qd_s$ and $q(r-d_s)$
colours respectively. The first colours all use $s$ and the second
never use $p$. Each row has exactly two terminals, so the displayed
counts follow. This proves sufficiency for integral counts and,
by clearing denominators and taking convex combinations, for real
counts. With the three demands free the same flow supplies integral
counts at scale one. To project onto them, impose the trial demands
at their three vertices on the same side. The cut conditions for a
feasible flow bound subset sums of the demands by integers. Since
their total is fixed, all nontrivial bounds are individual bounds.

In the original four bits, before undoing the passive flips, the
masks are $x,j,xkl$ respectively. Flip the three passive bits.
The first becomes full with $h=d_p$, and the others are opposite
pairs. Passing from pair counts to $w_j$ subtracts only integer
excesses. The projection thus has integral endpoints and fixed
sum. Its vertices are integral. To see that each minimum is zero,
start with a onefold table of the original piece. In any given
mode exchange one path in each paired set of rows of that mode.
This empties its free part. No exchange can create a complementary
pair in the full mode, since the empty mask is forbidden in these
coordinates. Each of the $L$ paired sets offers two pair modes.
All offers incident with one mode can be directed to it, which
gives $\sum u_j\ge2L$. The exchanges take place in $F$ itself,
so the exclusion of joint use of the two halves is respected.
\end{proof}

For a piece with a specified $h_0\in P_F$, call $C$ a
\emph{replacement at $h_0$} if it has the same terminals and degrees,
$h_0\in P_C$, and $\HH_C(q)\subseteq\HH_F(q)$ for all $q\ge1$.
A replacement is \emph{exact} if the latter sets agree at every scale.
Equality also gives $P_C=P_F$ by rationality and clearing denominators.

\begin{prop}\label{rooted}
Under the hypotheses of Lemma~\ref{box}, every $h_0\in P_F$ has
a replacement of width at most four with a bag containing all terminals.
\end{prop}
\begin{proof}
In the fixed case $L=0$ by the path exchange, and
Lemma~\ref{physical} with no offers applies.
For \eqref{boxeq}, let $\lambda$ be the chosen vector. Whenever
$\sum_j\lceil\lambda_j\rceil\le2L$, choose integers
\[
 \lceil\lambda_j\rceil\le u'_j\le u_j,\qquad \sum_j u'_j=2L.
\]
Make $L-u'_j$ offers between the other two pair modes. There are
$L$ offers and \eqref{orient} gives just the bounds $w_j\le u'_j$
and the fixed sum. Keep all excesses, including the $h$ full masks.
Lemma~\ref{physical} realises these data. The chosen vector survives
and Lemma~\ref{box} lifts every integral table.

Since the sum of the ceilings is at most $L+2$, the only exception
is $L=1$ with all three entries positive. Then $u=(1,1,1)$.
Replace the $h$ required full masks temporarily by $h$ extra copies
of a pair $D$ on the majority side of its mode. This preserves all
free counts. The resulting pair data have at least one excess pair.
Otherwise $h=0$ and $r=2$ with four terminal degrees one. A graph
with these degrees and all private degrees two consists of cycles
and two paths between terminals. On each path the two end bits
have fixed relative parity, even after the prescribed flips. Among
the three pair modes at least one violates that relation.

Designate an excess pair $ab$ and call the other terminals $c,d$.
Use two independent private centres with degrees to $a,b,c,d$
given by $(1,1,1,0)$ and $(1,1,0,1)$. These six edges realise
the excess $ab$ together with any one of the three complementary
pairs of rows. Indeed match $c,d$ together in one row and $a,b$
twice, or put $c,d$ in separate rows with different partners
from $a,b$ and use $ab$ in the last row. Add each remaining excess
pair as one spoke at each centre to the two different ends.
Every row uses two terminals. The degrees and $L=1$ already bound
each free count by one, so the three realisations and convexity
give the whole desired polytope. The centres can be eliminated
before the terminals, each with at most four neighbours.

Finally add $h$ edges on $\comp D$. They can be used only with
$D$, forming the full masks. Conversely the augmented pair table
has at least $qh$ copies of $D$ at scale $q$, enough to accommodate
these edges. The same argument works with weights. Restore the
terminal bits by relays and drop any unused padding.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Take one balanced law of $G$ and restrict it to every piece. Use
Proposition~\ref{rooted} at precisely those points. Keep the skeleton
edges and the joint masks in a sampled row. In each replacement
sample a row conditional on its mask. This gives a balanced law on
the new graph, including the correct marginal of every new edge.
Each terminal clique lies in a torso bag, so we may graft the rooted
decompositions there. The actual graph has width at most four.
Apply Theorem~\ref{whole}. The double table on each replacement
lifts with exactly its prescribed masks. Permute the lifted rows to
the corresponding slots of the cover. This works simultaneously
because private vertices and edge sets are disjoint.
\end{proof}

\begin{cor}\label{marked}
Add parallel copies of edges along a matching to a bipartite graph $H$,
obtaining an $r$-graph. If there is a set $S$ of at most two vertices
such that each component of $H-S$ contains at most two surviving
ends of the matching, the resulting graph has a $2$-cover.
\end{cor}
\begin{proof}
Keep $S$, all marked ends, the added edges and $H[S]$ in the skeleton.
Each component with its edges to $S$ gives a bipartite piece.
Off $S$ the torso is contained in the union of two matchings, so has
treewidth at most two. Insert $S$ in every bag.
\end{proof}

\section{What a clique on the roots costs}\label{sec:minor}

Write $C^+$ for the support of $C$ with its four terminals, now
called roots, completed to a clique. This section asks when we can
require $C^+$ to exclude $K_5$ as a minor. A useful observation is
that, for saturated $F$,
\begin{equation}\label{incl}
 \HH_C(q)\subseteq\HH_F(q)\ \ (q\ge1)
             \quad\Longleftrightarrow\quad P_C\subseteq P_F.
\end{equation}
For necessity, a point outside the closed polytope $P_F$ gives a
rational balanced law outside it by density. Clearing denominators
would violate the inclusion. Sufficiency follows by saturation.

\lead{Four triples}
If $C^+$ excludes $K_5$, each connected component off the roots
touches at most three roots. Otherwise contracting it gives the
fifth vertex of a $K_5$. Assign each component and its incident
edges to one of the four triples containing its contacts. Assign
each root edge once as well. For a group on a triple the mask
counts are forced. In even parity put $t=\sum d_i/2$. The pair $ij$
has count $t-d_k$ and the empty mask count $r-t$. In odd parity put
$h=(\sum d_i-r)/2$. The triple has count $h$ and singleton $i$
has count $d_i-h$. These counts are integral by handshaking.

Each such group has a simple realisation. For even parity use private
$x,y$ with $r-t$ copies of $xy$. For each pair $ij$, $i<j$, add
$xi,yj$ with its prescribed count. For odd parity use a centre with
the singleton spokes and add $h$ copies each of the first spoke and
the edge on the other two roots. In both constructions the prescribed
rows are explicit. The even construction eliminates $x$ then $y$
with at most three remaining neighbours, and the odd construction
eliminates its centre. Thus the four groups together use at most
eight private vertices and have width at most three rooted at the
four terminals.

The real counts of $C$ depend only on the four group histograms.
Indeed, any schedule of disjoint group masks with those marginals
lifts by conditioning. If $C$ has a $1$-table, its restrictions can
also be repeated and rearranged to lift any integral schedule.
Consequently the four-triple construction suffices for replacements
at a point of any saturated $F$, and for exact replacements when
$F$ has a $1$-table. For pieces in Lemma~\ref{box} both tests apply.

For clarity, let $A$ record the four group masks of a schedule row
by four ones among sixteen positions, and $B$ its union by one of
sixteen unit vectors. One column per disjoint tuple gives
\[
       P_C=\{Bz:Az=w,\ z\ge0\},\qquad
       \HH_C(q)=\{Bz:Az=qw,\ z\ge0\text{ integral}\}
\]
for the constructed pieces, with $w$ the group counts. For zero
through four odd groups the respective column counts are
$25,19,17,11,9$, obtained by assigning each root to one of its
three groups or to none and filtering by parity. To test exactness
for the boxes in Lemma~\ref{box}, test real inclusion and require
a schedule for each integral histogram of $F$ at scale one.
Indeed, an integral point of a dilated box splits into $q$ integral
base points by sending the three totals to $q$ bins of demand $L$
with arc capacities $u_j$. The equal fractional split proves
feasibility. Add the excesses back in each bin.

Even for a general target $F$, the inclusion from a constructed
piece can be checked through scale $26\cdot2^{13}$. The four group
totals coincide, so $\operatorname{rank}A\le13$. Each column has
norm two. By Hadamard's bound a vertex of $Az=w$, $z\ge0$, has a
common denominator at most $2^{13}$. Write $z/q$ as a convex
combination of at most 26 vertices. In the resulting expression
of $(q,z)$ by primitive integral rays, subtract the integer parts
of the coefficients. The integral remainder has scale less than
$26\cdot2^{13}$, and scale zero forces the zero vector. This gives
the claimed generating bound by concatenation.

\lead{Rows using exactly two roots}
We now work on the actual root labels $T=\{0,1,2,3\}$, without
flipping any bits. Suppose $F$ is saturated, $P_F$ uses only pairs
and its free counts satisfy exactly \eqref{boxeq}. Set
\[
 D_j=\{0,j\},\quad E_j=T\setminus D_j,\qquad
 b_j^D=(d_0+d_j-r)_+,\quad b_j^E=(r-d_0-d_j)_+ .
\]
The two counts are $b_j^D+w_j,b_j^E+w_j$. For a vector $x$ write
$x(U)=\sum_{i\in U}x_i$.

\begin{thm}\label{twostar}
Let $L>0$. A replacement at $\lambda$ with $K_5$-minor-free
root completion exists precisely when there is an integer vector $x$
with
\begin{gather}
 0\le x_i\le d_i,\quad x(T)=r,\quad
 \min_i x_i=\min_i(d_i-x_i)=0,\label{omit}\\
 \lambda_j\le v_j(x)\le u_j,\qquad
 v_j(x)=\min\{L,x(D_j)-b_j^D,x(E_j)-b_j^E\}.\label{max}
\end{gather}
An exact such replacement exists precisely when \eqref{omit} holds
and $v_j(x)=u_j$ for all $j$. In either case two private centres
suffice.
\end{thm}
\begin{proof}
Partition a proposed replacement into the four triple groups.
There are zero or two odd groups, since each row of the retained
law uses two roots. If all groups are even, each row has a pair
in one group. As $L>0$, two complementary pairs occur with positive
weight. They belong to different groups, since no triple contains
both. Exchange the local rows of one of these groups on equal
positive portions of the two rows. The result has an empty and a
full mask, in contradiction with \eqref{incl}.

With two odd groups, each supplies a singleton and all even groups
are empty. Their fixed histograms force this in every law. Hence the
real spectrum is that of two stars with spoke counts $x$ and $d-x$,
each missing a root. This gives \eqref{omit}. Conversely these
stars have rooted width at most three.

Given pair counts $n_{ij}$, assign each pair to the endpoint taken
by the first star, the other endpoint going to the second. The
flow criterion is
\[
            \sum_{\{i,j\}\subseteq U} n_{ij}\le x(U)
                       \qquad(U\subseteq T).
\]
It is integral at every scale. For triples and singletons the
inequalities follow from \eqref{omit}. The pair inequalities give
exactly the bounds in \eqref{max} on the free counts. These are the
actual maxima since the only other conditions are nonnegativity
and a fixed sum, and the stars admit a table by bipartite
edge-colouring. Thus the star pair is saturated. The conclusions
follow from \eqref{incl} and the actual maxima of $F$.
\end{proof}

When $L=0$ the positive pairs are mutually intersecting. Put their
multiplicities directly on the roots. At most one edge fits in a
row and the total forces one in every row.

\lead{Two different obstructions}
When $r=2L$ and all $d_i=L$, the possible vectors of maxima are
precisely the permutations of
\begin{equation}\label{balanced}
                   (L,s,L-s),\qquad s=0,\ldots,L.
\end{equation}
Indeed $x$ must have entries $0,L,s,L-s$ in some order. The
difference between retaining one law and retaining all laws is
visible in the two regions in Figure~\ref{regions}.

\begin{figure}[ht]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(338,115)
\multiput(18,21)(170,0){2}{%
 \color{quiet!70}\linethickness{.45pt}
 \strand{0}{0}{30}{42}{60}{84}\strand{60}{84}{90}{42}{120}{0}
 \put(0,0){\line(1,0){120}}
 \put(60,92){\makebox(0,0){\small$1$}}
 \put(-7,0){\makebox(0,0){\small$2$}}
 \put(127,0){\makebox(0,0){\small$3$}}}
\put(18,21){\color{ink}\linethickness{1.25pt}
 \put(40,0){\line(1,0){40}}\put(40,56){\line(1,0){40}}
 \strand{20}{28}{30}{42}{40}{56}\strand{80}{56}{90}{42}{100}{28}
 \strand{20}{28}{30}{14}{40}{0}\strand{80}{0}{90}{14}{100}{28}
 \nodept{20}{28}\nodept{40}{0}\nodept{80}{0}\nodept{100}{28}
 \nodept{40}{56}\nodept{80}{56}}
\put(188,21){\color{ink}\linethickness{1.25pt}
 \put(0,0){\line(1,0){120}}\put(30,42){\line(1,0){60}}
 \strand{0}{0}{15}{21}{30}{42}\strand{90}{42}{105}{21}{120}{0}
 \nodept{0}{0}\nodept{30}{42}\nodept{90}{42}\nodept{120}{0}
 \color{clay}\linethickness{.8pt}
 \strand{30}{42}{45}{21}{60}{0}\strand{90}{42}{75}{21}{60}{0}\nodept{60}{0}}
\put(78,3){\makebox(0,0){\small$L=3,\quad u=(2,2,2)$}}
\put(248,3){\makebox(0,0){\small$L=2,\quad u=(1,2,2)$}}
\end{picture}
\caption{The corners of each simplex represent the three pure modes.
On the left no rooted replacement can retain even one point.
On the right the two inner lines bound the overlapping regions of
two replacements, neither of which covers the whole trapezoid.}
\label{regions}
\end{figure}

For $r=6$ take two centres with spoke counts $(3,1,1,1)$ and
$(0,2,2,2)$. The flow calculation above, which does not require
omissions to compute the counts, gives $u=(2,2,2)$. Every vector
in \eqref{balanced} exceeds this bound somewhere. No rooted
replacement of any size works at any point.

For $r=4$ use a bipartite piece with the following matrix of
multiplicities. The rows are roots $0,1,2,3$ and a private vertex
$z$, the columns three private vertices.
\[
 \begin{pmatrix}
 2&0&0\\1&1&0\\0&1&1\\0&1&1\\1&1&2
 \end{pmatrix}.
\]
A row using roots $2,3$ forces $z$ to the first column, so $w_1\le1$.
To check all four vertices of the proposed box, the table gives
the part of the matrix used in the two rows covering root $0$.
Each three-digit entry is one row of multiplicities.
\begin{center}
\small
\begin{tabular}{@{}cccccc@{}}
\toprule
$w$ & $0$ & $1$ & $2$ & $3$ & $z$\\
\midrule
$(0,2,0)$ & 200 & 000 & 011 & 000 & 011\\
$(0,0,2)$ & 200 & 000 & 000 & 011 & 011\\
$(1,1,0)$ & 200 & 010 & 001 & 000 & 011\\
$(1,0,1)$ & 200 & 010 & 000 & 001 & 011\\
\bottomrule
\end{tabular}
\end{center}
Both batches factor by bipartite edge-colouring. Hence $u=(1,2,2)$
and Lemma~\ref{box} gives saturation. Every point satisfies
$w_2\le1$ or $w_3\le1$, so either $(1,1,2)$ or $(1,2,1)$ works
as a vector of maxima. No vector in \eqref{balanced} equals $u$.
Thus a replacement exists separately at every point but none is exact.

\section{The graph outside the piece}\label{sec:outside}

Completing a boundary to a clique protects against every exterior.
For a specified exterior this can be too restrictive. The example
with $r=6$ above admits a particularly simple illustration.

Multiply both spoke vectors by $m\ge1$, and put multiplicities
$m,2m,m,2m$ in cyclic order on the actual skeleton cycle $01230$.
The point $(m,0,2m)$ pairs each local row with one complementary
cycle edge, giving a $1$-cover. The first centre can be drawn inside
the cycle and the second outside. Yet $u=(2m,2m,2m)$ still forbids
every replacement with $K_5$-minor-free root completion.

The contrast persists at unbounded width. Replace the first centre
by $K_{r,r-1}$, $r=6m$, attaching its $r$ incident edges bijectively
to the larger part. Each row uses exactly one of these edges by
counting the two parts. Conversely factor $K_{r,r}$ and delete one
vertex on the smaller part's side. The $r$ rows leave each vertex
of the larger part free once. Repetition and permutation according
to the incident edge reconstruct every table. Thus the large piece
has precisely the same counts, while its support contains a $K_r$
minor by contracting $r-1$ disjoint edges. Returning to the two
centres gives an exact replacement that is planar in this exterior.

\lead{A onefold consequence}
Ma, Steffen, Wolf and Zhang \cite[Theorem 1.10]{Ma} transfer the planar
$q$-cover assertion at fixed $r,q$ to $K_5$-minor-free and
$K_{3,3}$-minor-free graphs and to simple supports of crossing number
at most one. The planar assertion for $q=1$ is stated in the recent
preprint of Jiang, Ma and Shi \cite{JMS}. We make the dependence
on that input explicit.

\begin{cor}\label{onefold}
Assume the planar $1$-cover assertion for degree $r$. Choose a
balanced law on the original graph. If replacing its pieces at the
induced points gives a graph in any of the three classes above,
then the original graph has a $1$-cover. In particular it suffices
that the torso and each root completion exclude $K_5$ as a minor.
\end{cor}
\begin{proof}
Conditional sampling and the inverse row permutation in the proof of
Theorem~\ref{main} work at scale one. For the last assertion, a
clique sum along at most four vertices preserves exclusion of $K_5$.
Some branch set of a proposed model avoids the clique, and all
branch sets avoiding it lie on the same side. Restricting the model
to that side preserves connectivity and adjacency via the clique.
The actual graph is a subgraph of the sum.
\end{proof}

Here is a sufficient test which also allows changes of polarity.
In the pair coordinates of Lemma~\ref{box}, temporarily replace $h$
full masks by a dominant pair $D$ as in Proposition~\ref{rooted}.
Suppose all positive pair excesses then contain a common root $a$,
with $a\in D$ if $h>0$. Index modes by the pairs $aj$. Let $P$
record the flips from the actual roots to these pair coordinates
and set $R=P\dd\{a\}$. Choose the integers $u'_j$ of
Proposition~\ref{rooted} with the additional conditions
\[
  u'_j=L\quad(j\in R\setminus\{a\}),\qquad
  \max_j u'_j=L\quad\text{if }a\in R .
\]
After flipping $a$, the singleton construction of
Lemma~\ref{physical} has centre $z$ adjacent only to the three
other roots, and $L-u'_j$ edges $aj$. If $h>0$ insert the $h$
edges on $\comp D$ now. They can only accompany the singleton
$D\setminus\{a\}$, since every triple intersects $\comp D$.
Undo $R$. Each relayed nonpivot has no edge to the old pivot.
Eliminate these vertices first, consecutively for the two ends
of $\comp D$ if both are relayed. Each sees at most three remaining
neighbours, including fill. A relayed pivot sees its new root and
at most two nonpivots. The centre sees at most three. This gives
a rooted width-three replacement. For at most three terminals the
explicit triple constructions of Section~\ref{sec:minor} suffice
whenever the original piece has a $1$-table.

\lead{Testing a specified exterior}
For supports with $k$ labelled roots let $C\oplus X$ identify equal
labels and take the simple union. For fixed $H$ record the finite set
\[
 \mathcal E_H(C)=\{Y: |V(Y)|\le k+|V(H)|,\ H\preceq C\oplus Y\},
\]
up to root-preserving isomorphism, where $\preceq$ denotes the minor
relation. By Fomin, Lokshtanov, Misra and Saurabh
\cite[Lemma 23]{FLMS}, a minor of the glued graph is witnessed by
root-preserving minors of the two sides of order at most $k+|V(H)|$
each. Consequently $H\preceq C\oplus X$ precisely when $X$ has a
root-preserving minor in $\mathcal E_H(C)$. Inclusion of the sets
for $C',C$ is equivalent to
\[
       H\preceq C'\oplus X\ \Longrightarrow\ H\preceq C\oplus X
                         \quad\text{for every }X .
\]
Necessity follows by testing the small graphs themselves. Compare
the boundary equivalences of \cite{BST}. The bound nine for $k=4$
and $H=K_5$ concerns minor witnesses, not the number of vertices
needed to realise matching counts.

\begin{cor}\label{wqo}
Fix $r,k$, a class of saturated pieces with integral $P_F$, and a
finite list of target minors. Every piece in the class has an exact
replacement in the same class of bounded order with the same sets
$\mathcal E_H$. Its support is a rooted minor of the given support,
with the multiplicity of each selected surviving edge unchanged.
\end{cor}
\begin{proof}
Only finitely many integral vectors of length $2^k$ have nonnegative
entries summing to $r$. Their subsets give finitely many possible
convex hulls and, by saturation, finitely many sequences of table
counts. Refine these classes by the finite sets $\mathcal E_H$.

Label each root distinctly, all other vertices alike, and each support
edge by its multiplicity in $\{1,\ldots,r\}$. Use equality on this
finite label set. The labelled minor theorem of Robertson and Seymour
\cite[Theorem 1.7]{RS}, orienting edges arbitrarily and then forgetting
directions, gives a well-quasi-order. In each class finitely many
minimal members suffice to lie below every member. Take the largest
of their orders. The root labels keep different roots in different
branch sets. The matching counts agree by the choice of class,
independently of how the minor model is realised.
\end{proof}

The same reasoning bounds a successful replacement at a specified
rational point if its coordinate denominators are bounded and the
target counts range over finitely many types. Classify successful
pieces by that point, the target type and the finite exterior tests.
This argument gives no numerical order bound. In particular the
dependence on $r$ cannot simply be removed while retaining the edge
labels. In a unit-multiplicity $K_{r,r}$ with four roots in one part,
a representative with the same labels and a private vertex needs at
least $r$ distinct neighbours there. For $r>3$ a representative on
the four roots alone cannot meet their degrees.

\medskip
\noindent{\small\textit{AI assistance.}
GPT-6.3-Astra and Codex assisted with the proofs, writing and verification code.\par}

\end{document}